\documentclass[11pt,a4paper]{article}
\usepackage[left=28mm,right=28mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Möbius Patterns of Boolean Functions at Fixed Sparsity},
 pdfsubject={Extremal combinatorics and one-way communication complexity},
 pdfkeywords={Boolean functions, Möbius sparsity, pattern complexity, intersection-closed families, AND functions, one-way communication complexity},pdflang={en},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\pat}{\operatorname{Pat}^{\mathrm M}}
\newcommand{\spar}{\operatorname{spar}}
\newcommand{\rk}{\operatorname{rank}_{\R}}
\newcommand{\AND}{\mathrm{AND}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\rootURL}{https://github.com/CARL-JOSEPH-LEE/mobius-patterns}
\newcommand{\proofCommit}{7f6c2a88097f75b05d77908f3eb643aa0bde0aa1}
\newcommand{\revURL}{\rootURL/blob/\proofCommit}
\newcommand{\lean}[2]{\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/0cf8095332bd25ec148072031d26039e97617d3f/lean/Conjectures/LogRank/MobiusPatternMaximum.lean\#L#1}{#2}}
\newcommand{\supplean}[3]{\href{\rootURL/blob/f2a9d00fc6492bdde49be49c8d83a55b5e6585bb/Paper/#1.lean\#L#2}{#3}}
\newcommand{\stacs}{https://drops.dagstuhl.de/storage/00lipics/lipics-vol219-stacs2022/LIPIcs.STACS.2022.49/LIPIcs.STACS.2022.49.pdf}

\begin{document}
\pdfbookmark[0]{Möbius Patterns of Boolean Functions at Fixed Sparsity}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{17.5}{22}\selectfont Möbius Patterns of Boolean Functions at Fixed Sparsity\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
A Möbius pattern records which monomials in the real multilinear expansion of a Boolean function evaluate to one at a given input. We prove that the maximum number of patterns for $s$ nonzero terms is $2^{\lceil s/2\rceil}+2^{\lfloor s/2\rfloor}-1$. A recursive selector attains this bound on $s$ variables for every $s\ge0$. This exponential growth refutes Conjecture~4.5 of Mande, Sanyal and Sherif (STACS 2022). For the upper bound, we use a local restriction that Booleanity imposes on the intersection-closed family of patterns. The bound sharpens when few monomials can be active alone. Among full AND matrices $(f(x\wedge y))_{x,y}$ of real rank $r\ge2$, the maximum deterministic one-way communication cost is $\lceil r/2\rceil+1$ bits. We formalize the {\hypersetup{urlcolor=black}\lean{863}{extremal theorem}} and the {\hypersetup{urlcolor=black}\supplean{Extremizers}{98}{refutation}} in Lean~4.
\end{abstract}

\section{Introduction}\label{intro}
At $z=1$ the expression $v-zv$ vanishes, yet both monomials still record the bit $v$. How many distinct patterns of active monomials can a Boolean function with $s$ terms produce?

Identify a Boolean input with the set $T$ of its coordinates equal to one. On a finite set of variables $X$, every $f\colon 2^X\to\{0,1\}$ has a unique expansion
\begin{equation}\label{eq:expansion}
 f(T)=\sum_{i=1}^{s} c_i\,\mathbf{1}_{M_i\subseteq T},
 \qquad M_i\subseteq X,\qquad c_i\in\R\setminus\{0\},
\end{equation}
with distinct $M_i$. In increasing order of $|T|$, recover the coefficient at $T$ by subtracting from $f(T)$ the sum of the coefficients at proper subsets. The \emph{Möbius sparsity} $\spar(f)=s$ counts every nonzero term, including a constant if present. For $[s]=\{1,\ldots,s\}$, put
\[
 P_f(T)=\{i\in[s]:M_i\subseteq T\},\qquad
 \pat(f)=\bigl|\{P_f(T):T\subseteq X\}\bigr|.
\]
Thus $P_f(T)$ records the active monomials before summation.

Mande, Sanyal and Sherif\first{1} introduced \emph{Möbius pattern complexity} to study one-way communication. They proved $\log_2\pat(f)\le 1+(\log_2 6)s/3$ (\href{https://arxiv.org/pdf/2105.01963v3\#page=16}{Claim~4.4} in the full version) and conjectured that $\log_2\pat(f)\le s^{1-\delta}$ for some absolute $\delta>0$ and all sufficiently large $s$ (\href{\stacs\#page=14}{Conjecture~4.5}, or \href{https://arxiv.org/pdf/2105.01963v3\#page=20}{Conjecture~4.7} in the full version).

\begin{theorem}\label{thm:main}
For every integer $s\ge0$, allowing any finite number of variables, we have
\begin{equation}\label{eq:maximum}
 \max_{\spar(f)=s}\pat(f)=2^{\lceil s/2\rceil}+2^{\lfloor s/2\rfloor}-1 .
\end{equation}
The maximum is attained with all nonzero coefficients in $\{-1,1\}$.
\end{theorem}

Thus the maximum of $\log_2\pat(f)$ is $s/2+O(1)$. The construction in Section~\ref{sec:selector} alone refutes the conjecture. By Lemma~\ref{lem:rows}, a matrix bound of Haemers and Peeters\first{2} already yields $\pat(f)=O(2^{s/2})$. To obtain the exact maximum, we track how many monomials can be active alone.

\newpage
\section{A selector attaining the bound}\label{sec:selector}
The addressing function with $k=2^m$ data bits, $m\ge1$, has $3^m$ terms and at least $2^k$ patterns (Mande, Sanyal and Sherif,\refn{1} Claims~\href{https://arxiv.org/pdf/2105.01963v3\#page=30}{A.3} and~\href{https://arxiv.org/pdf/2105.01963v3\#page=32}{A.4}). Our selector records $k$ data bits using two terms per bit for every $k\ge1$. For fresh Boolean variables $z,v$, define
\begin{equation}\label{eq:switch}
 \Phi(f)=(1-z)v+zf=v-zv+zf .
\end{equation}
When $z=0$ the output is $v$. When $z=1$ the output is $f$, yet the pattern still records $v$.

\begin{proposition}\label{prop:grow}
If $f(\varnothing)=0$, then
\[
 \spar(\Phi(f))=\spar(f)+2,\qquad
 \pat(\Phi(f))=2\pat(f)+1 .
\]
\end{proposition}
\begin{proof}
Multiplication by $z$ preserves distinctness, and only $v,zv$ contain $v$. List these two monomials first. At $z=1$, either $00$ or $11$ precedes any old pattern. At $z=0$, either $00$ or $10$ precedes a string of zeros. Since $f(\varnothing)=0$, no constant term occurs, so the empty input activates nothing. The all-zero string is therefore the only overlap.
\end{proof}

\Hd{Four terms.}Starting with zero and applying~\eqref{eq:switch} twice gives
\[
 f_4=v-zv+zu-zyu .
\]
The output is $v$ if $z=0$ and $u(1-y)$ if $z=1$. Table~\ref{tab:four} gives seven patterns. Section~\ref{sec:bound} shows that an eighth is impossible.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcc@{}}
\toprule
Input restriction & Patterns & New patterns\\
\midrule
$z=1,\ v=0$ & $0000,\ 0010,\ 0011$ & $3$\\
$z=1,\ v=1$ & $1100,\ 1110,\ 1111$ & $3$\\
$z=0$       & $0000,\ 1000$ & $1$\\
\bottomrule
\end{tabular}
\caption{Patterns in the order $v,zv,zu,zyu$. At $z=1$, changing $v$ switches $00$ to $11$ in the first two positions without changing the output. At $z=0$, only $1000$ is new.}\label{tab:four}
\end{table}

\Hd{All sparsities.}Start with $f_0=0$ on $X=\varnothing$ and $f_1=x_1$. Set $f_{s+2}=\Phi(f_s)$ using fresh variables at each step. The functions vanish at the empty input and all their nonzero coefficients are signs. Since $f_0$ has one pattern and $f_1$ has two, Proposition~\ref{prop:grow} gives
\begin{equation}\label{eq:parity}
 \pat(f_{2k})=2^{k+1}-1,\qquad
 \pat(f_{2k+1})=3\cdot2^k-1\qquad(k\ge0).
\end{equation}
This proves the lower bound in Theorem~\ref{thm:main}. The \supplean{Extremizers}{98}{even case} alone refutes the conjecture.

\begin{corollary}\label{cor:refute}
For every $C>0$ and $\delta>0$, there are arbitrarily large even integers $s$ and Boolean functions $f$ of sparsity $s$ for which $\pat(f)>2^{C s^{1-\delta}}$.
\end{corollary}
\begin{proof}
For every positive even $s$ with $s^\delta>2C$, equation~\eqref{eq:parity} gives
\[
 \log_2\pat(f_s)=\log_2(2^{s/2+1}-1)\ge s/2>C s^{1-\delta}.\qedhere
\]
\end{proof}

\newpage
\section{An inequality for intersection-closed families}\label{sec:family}
Since $P_f(T\cap U)=P_f(T)\cap P_f(U)$, the family $\F$ of patterns is closed under intersections. Booleanity imposes an additional restriction on the intervals of $\F$.

\begin{lemma}\label{lem:interval}
Give each element $i$ of a finite set a nonzero real weight $c_i$. Let $\F$ be a family of its subsets with $\sum_{i\in A}c_i\in\{0,1\}$ for every $A\in\F$. If $A,B\in\F$ and $A\subseteq B$, then
\begin{equation}\label{eq:condition}
 \bigl(A\cup\{i\}\in\F\ \text{for every }i\in B\setminus A\bigr)
 \quad\Longrightarrow\quad |B\setminus A|\le1.
\end{equation}
\end{lemma}
\begin{proof}
Let $u$ be the weight of $A$. Under the hypothesis on the left, adding any $i\in B\setminus A$ changes the weight from $u$ to $1-u$, since $c_i\ne0$. Thus all these $c_i$ equal $1-2u$. The weight of $B$ is $u+|B\setminus A|(1-2u)$, which lies in $\{0,1\}$ only if $|B\setminus A|\le1$.
\end{proof}

In the pattern family, the weight of $P_f(T)$ is precisely $f(T)$. In passing to smaller families we will retain~\eqref{eq:condition} without any need to track the weights. Put
\[
 a_n=2^{\lceil n/2\rceil},\quad b_n=2^{\lfloor n/2\rfloor},\quad
 G_n=a_n+b_n,\quad M(n,t)=G_n-2^{-t}a_n .
\]
\begin{theorem}\label{thm:family}
Let $\F$ be an intersection-closed family on $n$ elements satisfying~\eqref{eq:condition} for each $A,B\in\F$ with $A\subseteq B$. If $\F$ contains at most $t$ singletons for an integer $t\ge1$, then
\begin{equation}\label{eq:refined}
 |\F|\le M(n,t),\qquad
 |\F|\le G_n-2^{\max\{0,\lceil n/2\rceil-t\}} .
\end{equation}
In particular, $|\F|\le G_n-1$ without any restriction on the number of singletons.
\end{theorem}

The second bound follows by integrality. Setting $t=n+1$ gives the last assertion.

\Hd{Equality.}In the pattern family, $\{i\}$ occurs precisely when $M_i$ is inclusion-minimal among the supports (take $T=M_i$). For $s\ge3$, equality $\pat(f)=G_s-1$ requires at least $\lceil s/2\rceil$ such supports by~\eqref{eq:refined}, with $t$ the larger of one and the singleton count. The selector prefixes $00$ to each old singleton and adds just one, with only $v$ active. Thus $f_s$ attains this minimum.

The bound for $t=1$ is also sharp. For $n\ge1$ and a fresh bit $x$, the function $g=x(1-f_{n-1})$ has $n$ terms since $f_{n-1}(\varnothing)=0$. Only $x$ can be active alone. Setting $x=0$ gives the empty pattern, and setting $x=1$ recovers every old pattern with $x$ active. Hence $\pat(g)=1+\pat(f_{n-1})=G_{n-1}=M(n,1)$.

\section{Proof of the upper bound}\label{sec:bound}
For $n=4$, splitting on a coordinate and applying the unrestricted bound in dimension three gives only $5+5=10$. To reach seven, we track how new singletons on one side exclude coordinates on the other.

Fix a nonempty block $D$. Remove $D$ from members containing it and separately keep the members disjoint from $D$. Both families are intersection-closed and satisfy~\eqref{eq:condition}. For the first, reattach $D$ to the endpoints and each one-element extension. The second inherits~\eqref{eq:condition} directly. If every member contains or misses $D$, the two sizes sum to $|\F|$.

A coordinate $j$ \emph{forces} $D$ if every member containing $j$ contains $D$. We can discard such coordinates from the disjoint part. We use the identities
\begin{equation}\label{eq:ident}
 a_nb_n=2^n,\quad b_n\le a_n\le2b_n,\quad
 M(n+2,t)=2M(n,t),\quad M(n+1,1)=G_n.
\end{equation}
Also, $M(n,t)=(1-2^{-t})a_n+b_n$ is nondecreasing in $n$.

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:family}]
We use strong induction on $n$, simultaneously for all integers $t\ge1$. For $n=0$ we have $|\F|\le1\le M(0,t)$. If any coordinate is unused, delete it and apply induction and monotonicity. We may thus assume every coordinate occurs.

\Hd{Case 1. A minimal nonempty member $D$ has size at least two.}
By intersection closure and minimality, each member either contains or misses $D$. Put $p=n-|D|$. Suppose $r$ of the $p$ outside coordinates force $D$, and put $m=p-r$. The disjoint part uses at most $m$ coordinates and contains at most $t$ singletons.

In the other part, removing $D$ creates a singleton $\{j\}$ only if $D\cup\{j\}\in\F$. If $j$ does not force $D$, some member contains $j$ and misses $D$. Intersecting it with $D\cup\{j\}$ gives $\{j\}\in\F$. Thus at most $t+r$ singletons occur after removal. By induction,
\[
 |\F|\le M(p,t+r)+M(m,t).
\]
Write $P=a_p,\ Q=b_p,\ x=a_m,\ y=b_m$ and $\lambda=2^{-t}$. Using $2^rxy=PQ$ we obtain
\begin{align*}
 &2M(p,t)-M(p,t+r)-M(m,t)\\
 &\qquad=(1-2\lambda)(P-x)+(1-\lambda x/Q)(Q-y)\ge0,
\end{align*}
since $x\le P\le2Q$, $y\le Q$ and $\lambda\le1/2$. Hence $|\F|\le M(p+2,t)\le M(n,t)$.

\Hd{Case 2. Every minimal nonempty member is a singleton.}
Suppose first that all singletons occur. If a member $B$ had size at least two, intersecting two singletons in $B$ would give $\varnothing\in\F$, contradicting~\eqref{eq:condition} for $\varnothing,B$. Since $t\ge n$, we have $2^{-t}a_n\le1$. Also $G_n\ge n+2$ by $2^k\ge k+1$ for nonnegative integers $k$. Thus $|\F|\le n+1\le M(n,t)$.

In the remaining case choose $j$ with $\{j\}\notin\F$. The intersection of all members containing $j$ contains a minimal nonempty member $\{i\}$, where $i\ne j$. Let $d$ count the coordinates other than $i$ that force $\{i\}$. Then $d\ge1$ since $j$ is one of them. Put $m=n-1-d$. The members avoiding $i$ use at most $m$ coordinates and contain at most $t-1$ singletons.

Removing $i$ from the members containing it leaves at most $d$ singletons. If $\{k\}$ remains, then $k\ne i$ and $\{i,k\}\in\F$. The same argument with~\eqref{eq:condition} gives $\{k\}\notin\F$. Hence $k$ forces $\{i\}$, since otherwise an intersection would give $\{k\}$.

If $t=1$, then $\{i\}$ is the unique minimal nonempty member, so every nonempty member contains $i$. The unrestricted bound in dimension $n-1$ gives $|\F|\le1+(G_{n-1}-1)=M(n,1)$.

For $t\ge2$ put $u=a_n$, $x=a_m$, $y=b_m$ and $\lambda=2^{-t}$. Substituting $a_{n-1}=b_n$, $b_{n-1}=u/2$ and $2^{-d}b_n=2xy/u$ gives
\begin{align*}
 &M(n,t)-M(n-1,d)-M(m,t-1)\\
 &\qquad=\left(1-\frac{2x}{u}\right)\left(\left(\tfrac12-\lambda\right)u-y\right).
\end{align*}
We have $2x\le u$ since $m\le n-2$. Equality makes the product zero. Otherwise $4x\le u$ since $x$ and $u$ are powers of two. Then $y\le x\le u/4$ and $\lambda\le1/4$, so the product is again nonnegative. Induction now gives
\[
 |\F|\le M(n-1,d)+M(m,t-1)\le M(n,t).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:interval} and Theorem~\ref{thm:family} to $\F=\{P_f(T):T\subseteq X\}$. This gives $\pat(f)\le G_s-1$, and~\eqref{eq:parity} gives equality for every $s$.
\end{proof}

\newpage
\section{The exact cost of one-way communication}\label{sec:cost}
Alice has $T\subseteq X$ and Bob has $U\subseteq X$. Alice sends one fixed-length binary message. From it and $U$, Bob must compute $f(T\cap U)$ correctly on every input. Denote the minimum number of bits by $D^{\to}(f\circ\AND)$. The full communication matrix is
\[
 A_f=\bigl(f(T\cap U)\bigr)_{T,U\subseteq X}.
\]
The rank of $A_f$ counts monomials, and its distinct rows count patterns.

\begin{lemma}\label{lem:rows}
The matrix $A_f$ has real rank $\spar(f)$ and exactly $\pat(f)$ distinct rows. Consequently,
\[
 D^{\to}(f\circ\AND)=\ceil{\log_2\pat(f)}.
\]
\end{lemma}
\begin{proof}
For the rank identity see \href{https://arxiv.org/pdf/cs/9910010\#page=7}{Corollary~6} of Buhrman and de Wolf.\first{3} For the one-way identity see \href{\stacs\#page=12}{Claim~4.1} of Mande, Sanyal and Sherif.\refn{1} Index a square matrix $Z$ by all subsets of $X$, with $Z_{T,M}=\mathbf 1_{M\subseteq T}$. Let $D$ be diagonal with entry $c_i$ at $M_i$ and zeros elsewhere. Then
\begin{equation}\label{eq:rank}
 A_f=ZDZ^{\mathsf T}.
\end{equation}
Ordering all subsets by increasing cardinality makes $Z$ unit lower triangular. Hence $\rk A_f=\rk D=s$. Since $Z^{\mathsf T}$ is invertible, two rows of $A_f$ agree exactly when the corresponding rows of $ZD$ agree. The latter have entries $c_i\mathbf 1_{i\in P_f(T)}$ at the columns $M_i$, so equality is equivalent to equality of patterns.

If two rows differ, there is a column on which Bob must give different answers. Thus Alice must send distinct messages for the two rows. Conversely, she can send the index of her row among the distinct rows. Encoding $N$ indices by fixed-length binary strings costs exactly $\ceil{\log_2 N}$ bits.
\end{proof}

\begin{corollary}\label{cor:bits}
Over full Boolean AND matrices of real rank $r$,
\[
 \max_{\rk A_f=r}D^{\to}(f\circ\AND)
  =\begin{cases}
    0 & r=0,\\
    1 & r=1,\\
    \lceil r/2\rceil+1 & r\ge2.
  \end{cases}
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main} and Lemma~\ref{lem:rows}, the maximum number of distinct rows is $G_r-1$. For $r=0$ and $r=1$ this gives one and two rows, respectively. For $r\ge2$ we have $2\le b_r\le a_r$, hence $a_r<G_r-1\le2a_r$. Take the ceiling of the binary logarithm.
\end{proof}

\Hd{What interaction changes.}For $k\ge1$, number the switches of $f_{2k}$ from the outside in. Suppose Alice sets all switches to one and chooses her $k$ data bits freely. If Bob sets his first zero switch at $j$ and his $j$th data bit to one, then $f_{2k}(T\cap U)$ equals Alice's $j$th data bit. For this \href{\rootURL/blob/880ff9624510ec5dce2ce5d369d5f971bbb52b4a/Paper/Interaction.lean\#L115}{indexing task}, Alice must distinguish $2^k$ strings, requiring $k$ bits. On the full domain, \eqref{eq:parity} and Lemma~\ref{lem:rows} give $2^{k+1}-1$ distinct rows, so the exact one-way cost is $k+1$ bits.

If Bob speaks first, two short messages suffice on \emph{all} inputs. Let $a$ and $b$ be the positions of Alice's and Bob's first zero switches, respectively, using $k+1$ if there is no zero. Bob sends $b$. Alice computes $j=\min\{a,b\}$, the first zero position after the AND. She replies with $j$ if $j\le k$ and her $j$th data bit is one, and with $0$ otherwise. Bob outputs zero on reply $0$ and his $j$th data bit on reply $j>0$. Indeed, the selector returns the AND of the two data bits at the first zero switch, or $f_0=0$ if all switches are one. Each message has $k+1$ possible values, so $2\ceil{\log_2(k+1)}$ bits suffice.

\newpage
\section{Comparison with symmetric binary matrices}\label{sec:matrix}
Keep one representative of each distinct nonzero row of $A_f$ and the columns with the same indices. Call the resulting symmetric matrix $B$. By symmetry, each discarded column is zero or a copy of a retained column. Thus restriction preserves rank and all distinctions among the retained rows. In particular, $B$ has no zero or repeated rows.

Kotlov and Lovász\first{4} bounded the number of distinct neighborhoods in a graph of given rank. Haemers and Peeters\refn{2} extended the order bound to symmetric binary matrices with arbitrary diagonal. Their \href{https://emis.de/ft/34073\#page=2}{Theorem~2.1} already implies $\pat(f)=O(2^{s/2})$, since restoring the zero row adds at most one type. Theorem~\ref{thm:main} gives the exact value of the maximum for full AND matrices at each rank.

\Hd{The matrix of the selector.}For $f_s$ with $s\ge1$, removing the zero row type leaves $G_s-2$ types. Haemers and Peeters\refn{2} constructed matrices of this order in Proposition~2.2. Their alternative recursion on \href{https://emis.de/ft/34073\#page=3}{page~5} is realized by~\eqref{eq:switch}. Suppose $f(\varnothing)=0$ and write $E$ for the all-zero pattern of $f$. List the representatives defining $B$ twice, first with $(z,v)=(1,0)$ and then with $(1,1)$. Each pattern $P\ne E$ gives $00P$ and $11P$. Append the empty old input with $(z,v)=(0,1)$ and then $(1,1)$, giving $10E$ and $11E$. By the proofs of Proposition~\ref{prop:grow} and Lemma~\ref{lem:rows}, this omits only $00E$, the zero row pattern. In this order the reduced matrix is
\begin{equation}\label{eq:blocks}
 B'=\begin{pmatrix}
 B&B&\mathbf 0&\mathbf 0\\
 B&B&\mathbf 1&\mathbf 0\\
 \mathbf 0^{\mathsf T}&\mathbf 1^{\mathsf T}&1&1\\
 \mathbf 0^{\mathsf T}&\mathbf 0^{\mathsf T}&1&0
 \end{pmatrix}.
\end{equation}
If both switches are one, the entry comes from $f$. Otherwise it is the product of the data bits. The initial matrices for odd and even ranks are $[1]$ from $f_1$ and $\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$ from $f_2$. Our upper bound uses~\eqref{eq:condition} and does not extend by this argument to all symmetric binary matrices.

\Hd{Formalization.}The original Goldbach Lean~4 file proves the \lean{863}{exact maximum}, \lean{828}{attainment with signs} and both bounds in~\eqref{eq:refined} (\lean{515}{scaled} and \lean{536}{integer} forms). The \href{\rootURL}{companion repository} verifies the \href{\revURL/Paper/Refutation.lean\#L24}{refutation}, \href{\revURL/Paper/Rows.lean\#L67}{row count} and \href{\revURL/Paper/Rows.lean\#L81}{dyadic bounds}. It also formalizes the \supplean{Selector}{135}{selector recurrence}, \supplean{Extremizers}{62}{explicit extremizers}, \supplean{Results}{17}{interval lemma}, \supplean{Minimal}{30}{singleton requirement} and \supplean{Extremizers}{83}{sharpness for $t=1$}, as well as the \supplean{Rank}{90}{rank factorization}, \supplean{Communication}{57}{one-way maximum}, \supplean{Interaction}{98}{two-message protocol} and \supplean{Blocks}{147}{block recursion}.

\Hd{Acknowledgments.}I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for supporting this research and the developers of Lean and Mathlib for the formal verification tools.

\Hd{Use of AI.}OpenAI Codex assisted with the mathematical research, the Lean formalization and the preparation of this manuscript.

\end{document}